\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremSS}{Theorem SS}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\Ein}{\mathrm{Ein}}
\newcommand{\erf}{\mathrm{erf}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\acl}{\operatorname{acl}}
\newcommand{\Kexp}{K_{\exp}}
\newcommand{\Scal}{\mathcal{S}}

\begin{document}

\hypersetup{pdftitle={Complex conjugation and algebraic independence from pi of values of E-functions},pdfauthor={Shawn Krisman}}
\title[Conjugation and independence from $\pi$]{Complex conjugation and algebraic independence from $\pi$ of
values of E-functions}

\author{Shawn Krisman}


\begin{abstract}
Complex conjugation sends the value of an E-function with real Taylor coefficients at an algebraic point $\xi$ to its
value at $\bar\xi$. When the Siegel--Shidlovskii theorem shows that the values at $\xi$ and $\bar\xi$ together have
twice the transcendence degree of the values at $\xi$, a counting argument shows that, over any field $K$ stable under
conjugation, the values at $\xi$ lose at most half of the transcendence degree of $K$. In particular the full
Siegel--Shidlovskii count holds over $\overline{\mathbb{Q}}(\pi)$. We apply this to the error function, the exponential
integral and the Bessel function. For algebraic $\alpha$ with $\alpha^2\notin\mathbb{R}\cup i\mathbb{R}$ the numbers
$\mathrm{erf}(\alpha)$, $e^{\alpha^2}$ and $\pi$ are algebraically independent; for algebraic
$a\notin\mathbb{R}\cup i\mathbb{R}$ so are $\mathrm{Ein}(a)$, $e^a$ and $\pi$. For algebraic $\alpha$ with
$\alpha^2\notin\mathbb{R}$, the numbers $J_0(\alpha)$ and $J_0'(\alpha)$ are algebraically independent over the algebraic
closure of the field generated by $\pi$ and the values at algebraic points of all E-function solutions of linear differential systems whose differential Galois group has solvable
identity component. This field has infinite transcendence degree and contains $e$ and the values of the error function
and of the exponential integral at algebraic points. For instance, $\mathrm{ber}\,x+i\,\mathrm{bei}\,x$ and
$\mathrm{ber}'x+i\,\mathrm{bei}'x$ are algebraically independent over $\overline{\mathbb{Q}}(\pi,e)$ for every algebraic
$x>0$. The factor one half is optimal for an argument that uses only transcendence degrees, and for functions with real Taylor coefficients the method gives
nothing at real points.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Throughout, $\Qbar$ is the field of algebraic numbers in $\CC$ and $\sigma$ is complex conjugation. For a subset $X$ of
$\CC$ and a subfield $F$, $\acl F(X)$ denotes the algebraic closure of $F(X)$ in $\CC$.

The Siegel--Shidlovskii theorem \cite{Sie29,Shi89,Beu06} computes the transcendence degree over $\Qbar$ of the values
of E-functions at an algebraic point. It says nothing about the values together with $\pi$, $e$ or other constants
that are not themselves such values. Apart from the exponential function (see below), statements of this kind for
E-functions seem to have appeared only as consequences of conjectures; see Binyamini, Kiro, Kozma and Pila \cite[\S8]{BKKP}, who note that their
Bessel--Schanuel conjecture would imply algebraic independence of Bessel values over $\QQ(\pi)$.

We observe that complex conjugation gives such statements at non-real points. The idea is classical for the
exponential function: Ramachandra \cite{Ram68} and Diaz \cite{Dia04} use it to obtain transcendence results for
values of the exponential function, and Waldschmidt surveys it in \cite{Wal07}. For instance, Lindemann--Weierstrass
and conjugation show in one line that $e^\beta$ and $\pi$ are algebraically independent for algebraic
$\beta\notin\RR\cup i\RR$, and we claim no novelty for statements that involve only $\pi$ and exponentials. For E-functions with real Taylor
coefficients, the value at $\bar\xi$ is the conjugate of the value at $\xi$, and the Siegel--Shidlovskii theorem
applied to the two points jointly often gives twice the transcendence degree of one point. A real constant such as
$\pi$ is fixed by $\sigma$, so a relation over $\Qbar(\pi)$ at $\xi$ comes with a conjugate relation at $\bar\xi$, and
each constant is paid for only once while the transcendence degree is doubled. Lemma~\ref{lem:doubling} makes this
precise, and Theorem~\ref{thm:general} is the resulting statement for E-functions.

\subsection*{Results}

$G(z)=\int_0^ze^{-t^2}\,dt$, $\erf(z)=2G(z)/\sqrt\pi$, and $\Ein(z)=\int_0^z(1-e^{-t})\,t^{-1}\,dt$.

\begin{theorem}[Error function]\label{thm:erf}
Let $\alpha\in\Qbar$ with $\alpha^2\notin\RR$.
\begin{enumerate}[label=(\alph*)]
\item If $\alpha^2\notin i\RR$, then $\erf(\alpha)$, $e^{\alpha^2}$ and $\pi$ are algebraically independent. If moreover
$\operatorname{Re}\alpha^2\notin\QQ$, then $\erf(\alpha)$ and $e^{\alpha^2}$ are algebraically independent over
$\Qbar(\pi,e)$.
\item If $\alpha^2\in i\RR$, then $\erf(\alpha)$ is transcendental over $\Qbar(\pi,e^{\alpha^2})$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exponential integral]\label{thm:ein}
Let $a\in\Qbar\setminus\RR$.
\begin{enumerate}[label=(\alph*)]
\item If $a\notin i\RR$, then $\Ein(a)$, $e^a$ and $\pi$ are algebraically independent. If moreover
$\operatorname{Re}a\notin\QQ$, then $\Ein(a)$ and $e^a$ are algebraically independent over $\Qbar(\pi,e)$.
\item If $a\in i\RR$, then $\Ein(a)$ is transcendental over $\Qbar(\pi,e^a)$.
\end{enumerate}
\end{theorem}

For example, $\Ein(1+i)$, $e^{1+i}$ and $\pi$ are algebraically independent, and, since
$\Ein(i)=\gamma-\mathrm{Ci}(1)+i\,\mathrm{Si}(1)$ \cite[\S6.2]{DLMF}, the number
$\gamma-\mathrm{Ci}(1)+i\,\mathrm{Si}(1)$ is transcendental over $\Qbar(\pi,\cos1)$.

For the Bessel function we can take a much larger field of constants. Let $\Scal\subset\CC$ be the algebraic closure
of the field generated over $\Qbar$ by the values at algebraic points of E-functions whose differential system has a
differential Galois group with solvable identity component (Definition~\ref{def:S}). It has infinite transcendence
degree, is stable under $\sigma$, and contains $e^\beta$, $G(\beta)$ and $\Ein(\beta)$ for all $\beta\in\Qbar$
(Lemma~\ref{lem:S}). Put $\Scal_\pi=\acl\Scal(\pi)$; it contains $\pi$, $e$ and all $\erf(\beta)$ and $\Ein(\beta)$
with $\beta\in\Qbar$.

\begin{theorem}[Bessel function]\label{thm:bessel}
\begin{enumerate}[label=(\alph*)]
\item If $\alpha\in\Qbar$ and $\alpha^2\notin\RR$, then $J_0(\alpha)$ and $J_0'(\alpha)$ are algebraically independent
over $\Scal_\pi$.
\item There is at most one value of $\alpha^2$ with $\alpha\in\Qbar$, $\alpha^2\in\RR\setminus\{0\}$, for which
$J_0(\alpha)$ and $J_0'(\alpha)$ are algebraically dependent over $\Scal_\pi$; for it,
$\trdeg_{\Scal_\pi}\Scal_\pi(J_0(\alpha),J_0'(\alpha))=1$.
\end{enumerate}
\end{theorem}

In particular, for $\alpha^2\notin\RR$ the numbers $J_0(\alpha)$, $J_0'(\alpha)$, $\pi$ are algebraically independent,
and $J_0(\alpha)$, $J_0'(\alpha)$ are algebraically independent over $\Qbar(\pi,e)$. By the contiguity relations
$J_{n\pm1}(x)=\frac nxJ_n(x)\mp J_n'(x)$ the same holds for $J_n$, $n\in\ZZ$, in place of $J_0$. For the Kelvin
functions, $\mathrm{ber}\,x+i\,\mathrm{bei}\,x=J_0(xe^{3\pi i/4})$ \cite[10.61.1]{DLMF}, and $(xe^{3\pi i/4})^2=-ix^2$
is not real; since $\frac{d}{dx}J_0(xe^{3\pi i/4})=e^{3\pi i/4}J_0'(xe^{3\pi i/4})$, for algebraic $x>0$ the numbers $\mathrm{ber}\,x+i\,\mathrm{bei}\,x$ and
$\mathrm{ber}'x+i\,\mathrm{bei}'x$ are algebraically independent over $\Scal_\pi$.

\subsection*{What is new}
The functional independence results we use are in our earlier paper \cite{CE}, whose Propositions~4.1, 5.1 and~6.1
compute the relevant transcendence degrees at several scalings. The use of conjugation to eliminate \emph{one} real
constant between the points $s$ and $\bar s$ is in our paper \cite[Lemma~3.1, Remark~3.2]{RR}. The transcendence of
$\erf(\alpha)$ for $\alpha^2\notin\RR$ follows in one line from \cite[Theorem~1.5]{CE} (at most one exceptional pair
$\pm z_0$) and conjugation, and is not new here (see Remark~\ref{rem:erf}). What is new is the
transcendence-degree form over a conjugation-stable field (Lemma~\ref{lem:doubling}, Theorem~\ref{thm:general}),
the algebraic independence from $\pi$ in Theorems~\ref{thm:erf}--\ref{thm:bessel}, and the independence of Bessel
values over the field $\Scal$ of infinite transcendence degree (Proposition~\ref{prop:besselS}).

The statements that involve only $\pi$ and exponentials of algebraic numbers, such as the algebraic independence of
$e^{\alpha^2}$ and $\pi$, are classical consequences of Lindemann--Weierstrass and conjugation (and would also follow
from Schanuel's conjecture). Our proofs do not use Schanuel's conjecture or any of the recent claims about it, and the
statements about $\erf$, $\Ein$ and $J_0$ are not consequences of it.

\section{The doubling lemma}\label{sec:doubling}

\begin{lemma}[Doubling]\label{lem:doubling}
Let $F\subseteq K$ be subfields of $\CC$ with $\sigma(F)=F$, $\sigma(K)=K$ and $r=\trdeg_FK<\infty$. Let $x$ be a finite
tuple of complex numbers, $k$ a finite tuple in $K$, and $D_2=\trdeg_FF(x,\sigma x,k)$. Then
\[
\trdeg_KK(x)\ \ge\ \Bigl\lceil\frac{D_2-r}2\Bigr\rceil .
\]
\end{lemma}

\begin{proof}
Put $s=\trdeg_KK(x)$. Since $\sigma$ is a field automorphism of $\CC$ with $\sigma(K)=K$, it maps $K(x)$ onto
$K(\sigma x)$, so $\trdeg_KK(\sigma x)=s$. Since $F(x,\sigma x,k)\subseteq K(x,\sigma x)$,
\[
D_2\le\trdeg_FK(x,\sigma x)=r+\trdeg_KK(x,\sigma x)\le r+2s.\qedhere
\]
\end{proof}

The trivial bound is $\trdeg_KK(x)\ge\trdeg_FF(x)-r$. Lemma~\ref{lem:doubling} is better when $D_2$ is close to
$2\trdeg_FF(x)$, that is, when $x$ and $\sigma x$ are nearly independent; at real points ($\sigma x=x$) it is worse.
Applying the lemma to $K(y)$ in place of $K$ and to $k=y$ gives a relative form.

\begin{corollary}\label{cor:relative}
In Lemma~\ref{lem:doubling}, let $y$ be a finite tuple with $\sigma(K(y))=K(y)$, and put $u=\trdeg_KK(y)$ and
$D_2'=\trdeg_FF(x,\sigma x,y)$. Then $\trdeg_{K(y)}K(y)(x)\ge\lceil(D_2'-r-u)/2\rceil$.
\end{corollary}

\begin{remark}[Sharpness]\label{rem:sharp}
The factor $\frac12$ cannot be improved in terms of $D_2$ and $r$ alone. Let $\alpha\in\Qbar$ with
$\alpha^2\notin\RR\cup i\RR$, let $x=(G(\alpha),e^{-\alpha^2})$, $F=\Qbar$, and $K=\acl\Qbar(\operatorname{Re}G(\alpha),
\operatorname{Im}G(\alpha))$. Then $K$ is $\sigma$-stable, $r=2$ and $D_2=4$ (both by the proof of
Theorem~\ref{thm:erf}), and $G(\alpha)\in K$, so $\trdeg_KK(x)\le1=\lceil(D_2-r)/2\rceil$. Any improvement must use
more information about $K$ than its transcendence degree and its stability under $\sigma$.
\end{remark}

\subsection*{E-functions}
An E-function is a power series $f=\sum a_nz^n/n!$ with $a_n$ in a number field, such that the house of $a_n$ and a
common denominator of $a_0,\dots,a_n$ grow at most geometrically, and which satisfies a linear differential equation
over $\Qbar(z)$ (the strict sense of \cite{Beu06}). We use the following form of the Siegel--Shidlovskii theorem.

\begin{theoremSS}[{\cite[Ch.~4, \S4]{Shi89}, \cite[Thm.~1.1]{Beu06}}]
Let $f_1,\dots,f_N$ be E-functions with Taylor coefficients in a common number field, such that
$Y=(f_1,\dots,f_N)^T$ satisfies $Y'=AY$ with $A\in M_N(\Qbar(z))$, and let $\xi\in\Qbar\setminus\{0\}$ not be a pole of
$A$. Then $\trdeg_{\Qbar}\Qbar(f_1(\xi),\dots,f_N(\xi))=\trdeg_{\CC(z)}\CC(z)(f_1,\dots,f_N)$.
\end{theoremSS}

(The transcendence degree over $\Qbar(z)$ equals the one over $\CC(z)$, because the Taylor coefficients are algebraic:
a relation of bounded degree is a solution of a linear system with algebraic coefficients.) An inhomogeneous system
is covered by adjoining the constant $1$ to the vector.

For a power series $f$ with coefficients in $\Qbar$, let $f^\sigma$ be the series with conjugated coefficients. If $f$
is entire, then $\sigma(f(\xi))=f^\sigma(\bar\xi)$; if $f$ is an E-function solution of $Y'=AY$, then $f^\sigma$ is an
E-function solution of $Y'=A^\sigma Y$, whose poles are the conjugates of those of $A$. Hence, for a vector $f$ as in
Theorem SS, the vector $(f(\xi z),f^\sigma(\bar\xi z))$ satisfies a system over $\Qbar(z)$ for which $z=1$ is not a
pole.

\begin{theorem}\label{thm:general}
Let $f$ and $\xi$ be as in Theorem SS, let $D=\trdeg_{\CC(z)}\CC(z)(f)$, and suppose that
\[
\trdeg_{\CC(z)}\CC(z)\bigl(f(\xi z),f^\sigma(\bar\xi z)\bigr)=2D .
\]
Then for every $\sigma$-stable field $K\supseteq\Qbar$ with $\trdeg_{\Qbar}K=r<\infty$,
\[
\trdeg_KK(f(\xi))\ge D-\lfloor r/2\rfloor .
\]
In particular $\trdeg_KK(f(\xi))=D$ if $r\le1$, for example for $K=\acl\Qbar(\pi)$.
\end{theorem}

\begin{proof}
By Theorem SS at $z=1$, applied to $(f(\xi z),f^\sigma(\bar\xi z))$, the tuple $x=f(\xi)$ with $\sigma x=f^\sigma(\bar\xi)$
has $D_2=\trdeg_{\Qbar}\Qbar(x,\sigma x)=2D$. Lemma~\ref{lem:doubling} with $F=\Qbar$ and $k=\emptyset$ gives
$\trdeg_KK(x)\ge\lceil(2D-r)/2\rceil=D-\lfloor r/2\rfloor$, and $\trdeg_KK(x)\le\trdeg_{\Qbar}\Qbar(x)=D$.
\end{proof}

The hypothesis says that the scalings $\xi$ and $\bar\xi$ of the system are independent. If $f$ has real Taylor coefficients it fails when $\xi$ is real,
and it also fails when a symmetry of the system relates the two points: for the even function $J_0$ it fails exactly when
$\xi^2\in\RR$, and for $e^z$ it fails when $\xi,\bar\xi$ are linearly dependent over $\QQ$, that is, when
$\xi\in\RR\cup i\RR$.

\section{Functional and arithmetic inputs}\label{sec:inputs}

Let $\Kexp=\Qbar(e^\beta:\beta\in\Qbar)$, a $\sigma$-stable field. Recall the Lindemann--Weierstrass theorem
\cite[Ch.~1]{Bak75}: if $\beta_1,\dots,\beta_t\in\Qbar$ are linearly independent over $\QQ$, then
$e^{\beta_1},\dots,e^{\beta_t}$ are algebraically independent. We write
\[
E(w)={}_1F_1\bigl(\tfrac12;\tfrac32;-w\bigr)=\sum_{k\ge0}\frac{(-w)^k}{k!\,(2k+1)},\qquad E(w)+2wE'(w)=e^{-w},
\]
and $G(z)=zE(z^2)$. $E$ is an E-function in $w$, while $G$ and $e^{-z^2}$ are not E-functions in $z$; so all statements about $G$ go through
$E$ at the point $\alpha^2$. Both $E$ and $\Ein(z)=\sum_{k\ge1}(-1)^{k+1}z^k/(k\cdot k!)$ have rational Taylor
coefficients, and so has $J_0(z)=\sum_{k\ge0}(-1)^k(z/2)^{2k}/k!^2$.

\begin{lemma}\label{lem:expint}
Let $w_1,\dots,w_m\in\Qbar\setminus\{0\}$ be pairwise distinct. Then
\begin{enumerate}[label=(\alph*)]
\item $E(w_1),\dots,E(w_m)$ are algebraically independent over $\Kexp$;
\item $\Ein(w_1),\dots,\Ein(w_m)$ are algebraically independent over $\Kexp$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (b) is \cite[Prop.~6.1]{CE}. Part (a) is \cite[Prop.~5.1]{CE} with the field
$\Qbar(e^{-w_1},\dots,e^{-w_m})$ replaced by $\Kexp$, and the proof there gives it after one change, exactly as in the proof of \cite[Prop.~6.1]{CE}. An algebraic
relation over $\Kexp$ involves finitely many $e^{\beta_1},\dots,e^{\beta_t}$; take for $d_1,\dots,d_s$ a $\ZZ$-basis of
$\sum\ZZ w_i+\sum\ZZ\beta_j$ instead of $\sum\ZZ w_i$. With $y_j=e^{d_jz}$ and $k=\CC(\sqrt z)(y_1,\dots,y_s)$, the
exponents of $e^{-w_iz}$ in $y$ are still pairwise distinct and nonzero, so the argument of \cite[Prop.~5.1]{CE}
(Ostrowski's theorem and the denominator lemma \cite[Thm.~2.3, Lemma~2.4]{CE}) shows that the $E(w_iz)$ are
algebraically independent over $k$. Thus $(1,E(w_iz),e^{-w_iz},e^{\beta_jz})$, a solution of a system over $\Qbar(z)$
singular only at $0$, generates a field of transcendence degree $m+s$ over $\CC(z)$. By Theorem SS the values at $z=1$
have transcendence degree $m+s$, while $\Qbar(e^{-w_i},e^{\beta_j})\subseteq\Qbar(e^{\pm d_1},\dots,e^{\pm d_s})$ has
transcendence degree at most $s$.
\end{proof}

\subsection*{\texorpdfstring{The field $\Scal$}{The field S}}

\begin{definition}\label{def:S}
Let $\Scal$ be the algebraic closure in $\CC$ of the field generated over $\Qbar$ by all numbers $g_i(\xi)$, where
$g=(g_1,\dots,g_N)$ is a vector of E-functions with coefficients in a common number field satisfying $Y'=AY$ with
$A\in M_N(\Qbar(z))$, the differential Galois group of $Y'=AY$ over $\CC(z)$ has solvable identity component, and
$\xi\in\Qbar$ is not a pole of $A$.
\end{definition}

\begin{lemma}\label{lem:S}
\begin{enumerate}[label=(\alph*)]
\item $\Scal$ contains $e^\beta$, $E(\beta)$, $G(\beta)$ and $\Ein(\beta)$ for all $\beta\in\Qbar$; hence
$\Kexp\subseteq\Scal$ and $\trdeg_{\Qbar}\Scal=\infty$.
\item $\sigma(\Scal)=\Scal$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $c\in\Qbar$ the vectors $(e^{cz})$, $(E(cz),e^{-cz})$ and $(1,\Ein(cz),e^{-cz})$ satisfy systems over
$\Qbar(z)$ singular only at $0$. Their Picard--Vessiot extensions are generated over $\CC(z)$ by exponentials,
by $\sqrt z$ and by integrals: $\CC(z)(e^{cz})$, $\CC(z)(\sqrt z,e^{-cz},E(cz))$ (the equation $2wy'+y=0$ has the solution
$w^{-1/2}$) and $\CC(z)(\log z,e^{-cz},\Ein(cz))$ (the system for $(1,\Ein(cz),e^{-cz})$ has the solution $\log z$ with
$e^{-cz}$-component $0$). These are towers of an algebraic extension, an extension by an exponential
and an extension by an integral, so the identity components of the Galois groups are solvable \cite[Ch.~1]{vdPS03}.
Evaluating at $z=1$ gives the listed numbers ($G(\beta)=\beta E(\beta^2)$). By Lindemann--Weierstrass,
$\trdeg\Scal=\infty$.

(b) Let $g(\xi)$ be one of the generators. Then $\sigma(g(\xi))=g^\sigma(\bar\xi)$, where $g^\sigma$ is an E-function
vector satisfying $Y'=A^\sigma Y$ and $\bar\xi$ is not a pole of $A^\sigma$. The automorphism $\sigma$ of $\CC$, acting on
the coefficients of $\CC(z)$, commutes with $d/dz$. Transporting a Picard--Vessiot extension of $Y'=AY$ along it
gives a Picard--Vessiot extension of $Y'=A^\sigma Y$ whose Galois group is the image of the original one under
entrywise conjugation. This image is an algebraic group whose identity component, the image of the original identity
component, is solvable. So $\sigma$ maps a set of generators of $\Scal$ into $\Scal$, hence $\sigma(\Scal)\subseteq\Scal$,
and equality follows from $\sigma^2=1$.
\end{proof}

We do not know whether $\pi\in\Scal$, which is why Theorem~\ref{thm:bessel} is stated over $\Scal_\pi=\acl\Scal(\pi)$.

\begin{proposition}\label{prop:besselS}
Let $a_1,\dots,a_m\in\Qbar$ with $a_1^2,\dots,a_m^2$ pairwise distinct and nonzero. Then the $2m$ numbers $J_0(a_i)$,
$J_0'(a_i)$ are algebraically independent over $\Scal$.
\end{proposition}

\begin{proof}
A relation over $\Scal$ has coefficients algebraic over a field generated by finitely many generators $g_k(\xi_k)$,
$k=1,\dots,\ell$, as in Definition~\ref{def:S}, and algebraic independence over a field is the same as over its algebraic
closure. So it suffices to show that the numbers $J_0(a_i)$, $J_0'(a_i)$ are algebraically independent over
$\Qbar(g_k(\xi_k):k\le\ell)$.

All functions below are regarded as meromorphic functions on a small disc $D$ around $z=1$ that avoids the
singularities of the systems involved, so all the differential fields have field of constants $\CC$. Let
$j_i(z)=J_0(a_iz)$, which satisfies $z^2y''+zy'+a_i^2z^2y=0$, and let $\Phi$ be the vector consisting of
$j_i,j_i'$ ($i\le m$) and $g_k(\xi_kz)$ ($k\le\ell$). It is a vector of E-functions satisfying a block-diagonal system
over $\Qbar(z)$ for which $z=1$ is not a pole: the scaled Bessel equations are singular only at $0$, and $g_k(\xi_kz)$
satisfies $Y'=\xi_kA_k(\xi_kz)Y$. The substitution $z\mapsto\xi_kz$ is an automorphism of the differential field
$\CC(z)$ up to the constant factor $\xi_k$ in the derivation, so it identifies the Galois group of
$Y'=\xi_kA_k(\xi_kz)Y$ with that of $Y'=A_kY$; in particular its identity component is solvable.

Let $P$ be the Picard--Vessiot extension of $\CC(z)$ for the sum of all these systems, $P_1\subseteq P$ the one for the
Bessel blocks and $P_2\subseteq P$ the one for the $g$-blocks, with Galois groups $H$, $H_1$, $H_2$. Then $H\subseteq H_1\times
H_2$ surjects onto both factors. By \cite[(G2), Lemma~2.2]{CE}, $H_1=\SL^m$: each Bessel equation of order $0$ has
group $\SL$, and the exponential parts $\pm ia_iz$ at $\infty$ are pairwise different multisets since
$a_i\ne\pm a_j$. The group $H_2$ is a closed subgroup of the product of the Galois groups of the systems of the $g_k$,
so its identity component is solvable.

Let $N_1=\{h\in H_1:(h,1)\in H\}$ and $N_2=\{h\in H_2:(1,h)\in H\}$. By Goursat's lemma, $H$ induces an isomorphism of
algebraic groups $H_1/N_1\cong H_2/N_2$ (a bijective morphism of algebraic groups in characteristic $0$ is an
isomorphism). The group $H_1/N_1$ is a quotient of the connected semisimple group $\SL^m$, so it is connected and
semisimple or trivial. Then $H_2/N_2$ is connected, so it is the image of $H_2^\circ$ and is solvable. Hence both are
trivial, $N_1=H_1$, and $H=H_1\times H_2$. By the Galois correspondence,
$\trdeg_{\CC(z)}P=\dim H=\trdeg_{\CC(z)}P_1+\trdeg_{\CC(z)}P_2$, so $P_1$ and $P_2$ are algebraically disjoint over $\CC(z)$.

The functions $j_i,j_i'$ lie in $P_1$ and are algebraically independent over $\CC(z)$: by \cite[Prop.~4.1]{CE} the values
$J_0(a_i)$, $J_0'(a_i)$ are algebraically independent, and Theorem SS for the Bessel blocks alone turns this into the
functional statement. By disjointness they stay algebraically independent over $\CC(z)(g_k(\xi_kz):k\le\ell)\subseteq
P_2$. Hence
\[
\trdeg_{\CC(z)}\CC(z)(\Phi)=2m+\trdeg_{\CC(z)}\CC(z)(g_k(\xi_kz):k\le\ell).
\]
Theorem SS at $z=1$, applied to $\Phi$ and to the $g$-part alone, transfers this equality to the values, which is the
claim.
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}

Two facts about a nonzero complex number $c$ are used repeatedly. If $c\notin\RR\cup i\RR$, then $c$ and $\bar c$ are
linearly independent over $\QQ$: $\bar c=qc$ with $q\in\QQ$ forces $|q|=1$, and $\bar c=\pm c$ means $c\in\RR\cup i\RR$. If
moreover $\operatorname{Re}c\notin\QQ$, then $1,c,\bar c$ are linearly independent over $\QQ$: from $p+qc+q'\bar c=0$ the
imaginary part gives $q=q'$, then $p+2q\operatorname{Re}c=0$ gives $q=p=0$.

\begin{proof}[Proof of Theorem~\ref{thm:erf}]
Let $c=\alpha^2$ and $x=(G(\alpha),e^{-c})$. Since $E$ has rational coefficients, $\sigma G(\alpha)=\bar\alpha
E(\bar c)=G(\bar\alpha)$, so $\sigma x=(G(\bar\alpha),e^{-\bar c})$. Since $\sqrt\pi$ is algebraic over $\Qbar(\pi)$,
$\acl\Qbar(\pi,\erf(\alpha),e^{c})=\acl\Qbar(\pi,G(\alpha),e^{-c})$, and it suffices to prove the statements for
$G(\alpha)$ in place of $\erf(\alpha)$.

(a) Here $c,\bar c$ are distinct, nonzero and linearly independent over $\QQ$. By Lemma~\ref{lem:expint}(a), $E(c)$ and
$E(\bar c)$ are algebraically independent over $\Kexp$, and by Lindemann--Weierstrass $e^{-c},e^{-\bar c}$ are
algebraically independent. Hence $D_2=\trdeg\Qbar(x,\sigma x)=4$. Lemma~\ref{lem:doubling} with $F=\Qbar$,
$K=\acl\Qbar(\pi)$ (so $r=1$) gives $\trdeg_KK(x)\ge2$; together with the transcendence of $\pi$, the numbers $G(\alpha)$,
$e^{-c}$, $\pi$ are algebraically independent. If $\operatorname{Re}c\notin\QQ$, then $e,e^{-c},e^{-\bar c}$ are
algebraically independent, and $D_2=\trdeg\Qbar(x,\sigma x,e)=5$. With $K=\acl\Qbar(\pi,e)$, $r\le2$ and $k=(e)$,
Lemma~\ref{lem:doubling} gives $\trdeg_KK(x)\ge\lceil3/2\rceil=2$.

(b) Here $\bar c=-c\ne c$. By Lemma~\ref{lem:expint}(a) applied to $(c,-c)$, the numbers $E(c)$, $E(-c)$ are
algebraically independent over $\Kexp\ni e^{c}$, and $e^c$ is transcendental, so
$\trdeg\Qbar(G(\alpha),G(\bar\alpha),e^{c})=3$. Let $L=\acl\Qbar(\pi,e^c)$. Since $\sigma(e^c)=e^{-c}$, $\sigma(L)=L$. If
$G(\alpha)\in L$, then $G(\bar\alpha)=\sigma G(\alpha)\in L$, and $3\le\trdeg L\le2$, a contradiction. (This is
Corollary~\ref{cor:relative} with $K=\acl\Qbar(\pi)$ and $y=(e^c)$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ein}]
The same, with Lemma~\ref{lem:expint}(b) and $x=(\Ein(a),e^a)$: $\Ein$ has rational coefficients, so
$\sigma x=(\Ein(\bar a),e^{\bar a})$; no square root is needed. In (a), $D_2=4$, and $D_2=5$ with $k=(e)$ if
$\operatorname{Re}a\notin\QQ$. In (b), $\trdeg\Qbar(\Ein(a),\Ein(-a),e^a)=3$ and $L=\acl\Qbar(\pi,e^a)$ is
$\sigma$-stable.
\end{proof}

For the example after Theorem~\ref{thm:ein}: $\acl\Qbar(\pi,e^i)=\acl\Qbar(\pi,\cos1)$, since $e^i=\cos1+i\sin1$ and
$\sin^21=1-\cos^21$.

\begin{proof}[Proof of Theorem~\ref{thm:bessel}]
By Lemma~\ref{lem:S}(b), $F=\Scal$ and $K=\Scal_\pi$ are $\sigma$-stable, and $\trdeg_\Scal\Scal_\pi\le1$.

(a) Let $x=(J_0(\alpha),J_0'(\alpha))$. As $J_0$ has rational coefficients, $\sigma x=(J_0(\bar\alpha),J_0'(\bar\alpha))$.
Since $\alpha^2\notin\RR$, the numbers $\alpha^2,\bar\alpha^2$ are distinct and nonzero, so
Proposition~\ref{prop:besselS} gives $D_2=\trdeg_\Scal\Scal(x,\sigma x)=4$, and Lemma~\ref{lem:doubling} with $r\le1$
gives $\trdeg_KK(x)\ge2$.

(b) If $\alpha_1,\alpha_2\in\Qbar$ have distinct squares, then by Proposition~\ref{prop:besselS} the four numbers
$J_0(\alpha_i),J_0'(\alpha_i)$ have transcendence degree $4$ over $\Scal$, hence at least $3$ over $K$. So at most one of
the two pairs is algebraically dependent over $K$, and each pair has transcendence degree at least $2-1=1$ over $K$.
\end{proof}

For $J_n$: for $x\in\Qbar\setminus\{0\}$ the map $(J_n(x),J_n'(x))\mapsto(J_{n+1}(x),J_{n+1}'(x))$ given by the
contiguity relations and Bessel's equation is linear and invertible with coefficients in $\QQ(x)$. So
$\Qbar(J_n(\alpha),J_n'(\alpha))=\Qbar(J_0(\alpha),J_0'(\alpha))$ for all $n\in\ZZ$.

\section{Remarks}\label{sec:remarks}

\begin{remark}[Transcendence of $\erf$]\label{rem:erf}
By \cite[Theorem~1.5]{CE} there is $z_0$ with $\{z\in\Qbar\setminus\{0\}:\erf(z)\in\Qbar\}\subseteq\{\pm z_0\}$. If
$\erf(\alpha)=\beta\in\Qbar$, then $\erf(\bar\alpha)=\bar\beta\in\Qbar$, so $\bar\alpha=\pm\alpha$, that is,
$\alpha^2\in\RR$. So the exceptional point, if any, satisfies $z_0^2\in\RR$, and $\erf(\alpha)$ is transcendental for
algebraic $\alpha$ with $\alpha^2\notin\RR$. Theorem~\ref{thm:erf} strengthens this to independence from $e^{\alpha^2}$
and $\pi$. Whether $\erf(x)$ is transcendental for every nonzero real algebraic $x$ remains open (compare \cite{MSE}).
\end{remark}

\begin{remark}[Real points]\label{rem:real}
At a real point, for functions with real Taylor coefficients, $\sigma x=x$, so $D_2=\trdeg\Qbar(x)$ and Lemma~\ref{lem:doubling} gives less than the trivial bound.
Nothing is gained there, by Remark~\ref{rem:sharp}, unless something beyond the transcendence degree of $K$ and its
stability under $\sigma$ is used. For instance, the method says nothing about $\erf(1)$, $J_0(1)$ or Gompertz's constant
relative to $\pi$; Theorem~\ref{thm:bessel}(b) is only a counting statement. Likewise $\sqrt\pi=2\lim_{x\to\infty}G(x)$ is
a value at infinity and lies outside the scope of the Siegel--Shidlovskii theorem.
\end{remark}

\begin{remark}[Other constants]
Lemma~\ref{lem:doubling} applies to any $\sigma$-stable field. For example, for algebraic $\alpha$ with $\alpha^2\notin\RR$
and any real numbers $\kappa_1,\kappa_2,\kappa_3$, at least one of $J_0(\alpha)$, $J_0'(\alpha)$ is transcendental over
$\acl\Scal(\kappa_1,\kappa_2,\kappa_3)$, because $D_2=4$ over $\Scal$ and $r\le3$. Over a $\sigma$-stable field of
transcendence degree $r$ the loss is at most $\lfloor r/2\rfloor$ (Theorem~\ref{thm:general}), compared with $r$ for
plain counting. Counting at full cost is used, for example, in a recent preprint of Zhang \cite{Zha26}, which bounds
the transcendence degree of connection values together with Euler's constant, logarithms and $\pi$ at real points. The
proof of Theorem~\ref{thm:bessel}(a) works verbatim with $\pi$ replaced by any real number $\kappa$, or with $\Scal_\pi$
replaced by any $\sigma$-stable field of transcendence degree at most $1$ over $\Scal$.
\end{remark}

\begin{remark}[Related recent work]
Long and Le Blanc \cite{Lon26} prove transcendence and linear-relation statements over $\Qbar$ for compact
exponential periods $\int_\Gamma re^{q}\,dx$ on the affine line, a class that contains $G(\alpha)$; according to its
accompanying repository, the series does not assert independence from $\sqrt\pi$ or from values of the Gamma
function. A recent preprint of Wang \cite{Wan26} proves, under an
unproved hypothesis, algebraic independence of two six-Bessel moments over a field of periods with solvable
monodromy, which is close in spirit to Proposition~\ref{prop:besselS}. These works are recent and unrefereed.
\end{remark}

\subsection*{Numerical checks}
The ancillary script \texttt{code/check\_identities.py} checks, with \texttt{mpmath} at $60$ digits, the identities used
above: $G(\alpha)=\alpha E(\alpha^2)$, $\sigma E(\alpha^2)=E(\bar\alpha^2)$ and $\erf=2G/\sqrt\pi$ at three non-real
points; the series for $\Ein$ against its integral; $\sigma J_0(\alpha)=J_0(\bar\alpha)$; the formula for $\Ein(i)$; and
the Kelvin function identities for $\mathrm{ber}$, $\mathrm{bei}$ and their derivatives. The largest residual is
$2\cdot10^{-60}$. The proofs do not depend on these checks.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}